\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Sharp gapless spectral-bin precision with unequal power-law marginals},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm d}
\newcommand{\F}{\mathcal F_w}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Sharp gapless spectral-bin precision with unequal power-law marginals}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Bounded relative boosts probe a cross spectral measure through its Fourier transform. We study the precision of one gapless spectral bin when the two known diagonal laws may differ: their geometric-mean density is comparable to $|x|^\alpha$ with fixed $\alpha\ge0$ at the bin boundary. For deterministic complex error at most $\delta$ per reading, the minimax bin error is of order
$(\log\log(1/\delta)/\log(1/\delta))^{\alpha+1}$. A normalized Jacobi witness gives the lower bound even for the entire noisy Fourier window, preserving both marginal laws and exact vector orthogonality. A positive trigonometric kernel and an exact sine transformation attain the rate with finitely many predetermined tags. The result concerns an explicit spectral envelope, not realization of that envelope in a gravitational source algebra.
\end{abstract}

\section{Model and sharp precision}
The comparison of relative boosts in the null-cone quantization proposal of Chandrasekaran \cite{ch} involves the cross spectral element
\begin{equation}
 \omega(a^\dagger\alpha_\eta(b))=
 \int\exp\!\left(\frac{i\eta(\mathcal A'-\mathcal A)}
 {8\pi G_N\hbar}\right)\langle a|P(\dd\mathcal A')|b\rangle_\omega ,
 \label{eq:physical}
\end{equation}
where $P$ is the area spectral measure and $\mathcal A$ is the incoming reference area (Eq.~(7.1) of Ref.~\cite{ch}). This identifies an inverse problem for intermediate-area overlap. We stipulate a spectral model to quantify its precision, rather than deduce a class of gravitational states.

Fix known $A_c>R>0$ and write $x=(\mathcal A'-A_c)/R\in[-1,1]$. Let $\rho_a,\rho_b$ be any two known Lebesgue probability densities on $[-1,1]$, not necessarily equal or symmetric. Suppose the geometric mean
\begin{equation}
 w(x)=\sqrt{\rho_a(x)\rho_b(x)},\qquad
 c|x|^\alpha\le w(x)\le C|x|^\alpha\quad\text{a.e.},
 \label{eq:weight}
\end{equation}
with fixed $\alpha\ge0$ and $0<c\le C<\infty$. Only feasible density pairs are considered. There is no gap in the support at $x=0$. On $L^2([-1,1],\dd x;\mathbb C^2)$ the area operator multiplies by $A_c+Rx$; it is bounded, strictly positive and self-adjoint. Its spectral projections multiply by $\mathbf1_{\{A_c+Rx\in S\}}$ for Borel $S$. With the inner product conjugate-linear in the first entry, take
\[
 a=(\sqrt{\rho_a},0),\qquad
 b_f=(\sqrt{\rho_b}f,\sqrt{\rho_b}\sqrt{1-|f|^2}),\qquad
 \F=\{f:\ |f|\le1\text{ a.e.},\ \textstyle\int_{-1}^1 wf\,\dd x=0\},
\]
where $f$ is measurable and complex-valued. These are orthogonal unit vectors, and their two diagonal area measures are precisely the pushforwards of $\rho_a\dd x$ and $\rho_b\dd x$, independently of $f$. Their cross entry is the pushforward of $wf\dd x$. The pair's matrix-valued measure has pointwise density
\[
 \begin{pmatrix}\rho_a&wf\\w\bar f&\rho_b\end{pmatrix}\succeq0
\]
because its diagonal is nonnegative and its determinant is $w^2(1-|f|^2)\ge0$. No scalar positivity of the cross density is assumed. Cauchy--Schwarz gives $\int w\,\dd x\le1$.

Remove the known phase in \eqref{eq:physical} due to $A_c-\mathcal A$ and put $t=\eta R/(8\pi G_N\hbar)$. The observations and target in the specified envelope are
\begin{equation}
 Y_f(t)=\int_{-1}^1 e^{itx}w(x)f(x)\,\dd x,\qquad
 z(f)=\int_0^1 w(x)f(x)\,\dd x.
 \label{eq:obs}
\end{equation}
Each actual tag $t\in[-T,T]$, with $T>0$ fixed, returns $Y_f(t)+e$ for arbitrary complex $|e|\le\delta$. Phase removal preserves this error bound. Let $R_\delta$ be the infimum over finite predetermined tag sets and estimators of the worst absolute target error over $f\in\F$ and permitted errors. Tag count may depend on $\delta$; no moment oracle or statistical assumption is made.

\begin{theorem}\label{thm:main}
For each fixed $\alpha,c,C,T$ as above there are positive constants $B_-,B_+,\delta_0$ depending only on these parameters, such that for every feasible marginal pair and $0<\delta<\delta_0$,
\[
 B_-\left(\frac{\log\log(1/\delta)}{\log(1/\delta)}\right)^{\alpha+1}
 \le R_\delta\le
 B_+\left(\frac{\log\log(1/\delta)}{\log(1/\delta)}\right)^{\alpha+1}.
\]
The lower bound holds even for the whole noisy continuum $[-T,T]$. The upper bound uses $O(\log(1/\delta)/\log\log(1/\delta))$ actual predetermined tags.
\end{theorem}
The power $\alpha+1$ is determined by the known geometric-mean envelope. The proof does not require regularity of $f$ or of either individual marginal density.

\section{A bounded Jacobi witness}
Write $\beta=\alpha/2$ and, for an integer $k\ge1$, set $M_k=(\beta+1)_k/k!$, where $(a)_j$ is the rising factorial. Define
\begin{equation}
 Q_k(u)=\sum_{j=0}^k q_j u^j,\qquad
 q_j=(-1)^j\binom{k}{j}\frac{(\beta+j+1)_k}{(\beta+1)_k}.
 \label{eq:poly}
\end{equation}
This is a normalized shifted Jacobi polynomial; the following elementary arguments give both its uniform cap and its exact weighted moments.

The coefficient ratio is
\[
 \frac{q_{j+1}}{q_j}=-\frac{(k-j)(k+\beta+j+1)}{(j+1)(j+\beta+1)}
 \qquad (0\le j<k).
\]
Substituting this recurrence into the polynomial ODE gives
\[
 u(1-u)Q_k''+[\beta+1-(\beta+2)u]Q_k'+\lambda_k Q_k=0,
 \qquad \lambda_k=k(k+\beta+1)>0.
\]
To verify the endpoint values, expand $(u-1)^k$ in
\[
 J_k(u)=\frac{u^{-\beta}}{k!}\frac{\dd^k}{\dd u^k}
 \big[u^{k+\beta}(u-1)^k\big],\qquad 0<u\le1.
\]
The resulting polynomial equals $(-1)^k M_k Q_k$. At $u=1$ only the term differentiating $(u-1)^k$ exactly $k$ times survives, giving $J_k(1)=1$. Hence $Q_k(0)=1$, $Q_k(1)=(-1)^k/M_k$, and $M_k\ge1$ since $\beta\ge0$. The derivative energy
\[
 E(u)=Q_k(u)^2+\frac{u(1-u)}{\lambda_k}Q_k'(u)^2
\]
satisfies, by the ODE,
\[
 E'(u)=\frac{-(2\beta+1)+(2\beta+2)u}{\lambda_k}Q_k'(u)^2 .
\]
The prefactor changes from negative to positive once in $(0,1)$. Thus $E(u)\le\max(E(0),E(1))=1$, so $\norm{Q_k}_{L^\infty[0,1]}=1$. This recovers the classical Jacobi endpoint bound \cite{sz,dlmf}.

For $s>0$, termwise integration gives the rational identity
\begin{equation}
 I_k(s):=\int_0^1 u^{s-1}Q_k(u)\,\dd u
 =\sum_{j=0}^k\frac{q_j}{s+j}
 =\frac{(\beta+1-s)_k}{M_k(s)_{k+1}}.
 \label{eq:mellin}
\end{equation}
Indeed the last rational function is proper, has only the simple poles $-j$, $0\le j\le k$, and its residue at $-j$ is
$(\beta+1+j)_k/[M_k(-1)^j j!(k-j)!]=q_j$. The difference with the sum is a polynomial tending to zero at infinity. In particular, $I_k(\beta+j+1)=0$ for $0\le j<k$. This proof avoids integrating derivatives at a fractional-power endpoint.

For the actual given marginals define a real witness
\begin{equation}
 f_k(x)=\frac{c|x|^\alpha}{w(x)}\operatorname{sgn}(x)Q_k(x^2)
 \label{eq:witness}
\end{equation}
where the comparison in \eqref{eq:weight} holds and $w>0$, and zero otherwise. The excluded points are null, and $|f_k|\le1$. The cross density $wf_k$ is odd regardless of the asymmetry of the marginal pair. All its even moments vanish, including its mean. For $0\le j<k$,
\[
 \int_{-1}^1 x^{2j+1} w(x)f_k(x)\,\dd x
 = c\int_0^1 u^{\beta+j}Q_k(u)\,\dd u=0 .
\]
Thus $\pm f_k\in\F$ and all cross moments through degree $2k$ vanish exactly. Their bin targets are opposite and, by \eqref{eq:mellin},
\begin{equation}
 z_k:=z(f_k)=\frac{c}{2}I_k\left(\beta+\frac12\right)
 =\frac{c\,d_k}{2M_k}B\left(\beta+\frac12,k+1\right)>0,
 \qquad d_k=\frac{(1/2)_k}{k!},
 \label{eq:beta}
\end{equation}
where $B(s,t)=\int_0^1u^{s-1}(1-u)^{t-1}\dd u$ is the beta function.
The fixed-parameter gamma ratios from Stirling's formula give
\[
 M_k\sim\frac{k^\beta}{\Gamma(\beta+1)},\qquad
 d_k\sim(\pi k)^{-1/2},\qquad
 B\left(\beta+\frac12,k+1\right)\sim\Gamma\left(\beta+\frac12\right)k^{-\beta-1/2}.
\]
Consequently
\begin{equation}
 z_k\sim\frac{c\,\Gamma(\beta+1)\Gamma(\beta+1/2)}{2\sqrt\pi}
 k^{-(\alpha+1)} .
 \label{eq:zrate}
\end{equation}
For $\alpha=0$ the exact value is $c/(2k+1)$. In all cases the constant is independent of the particular marginal pair.

\section{Indistinguishability on the full boost window}
With $L=\log(1/\delta)$ let $k=\lceil L/\log L\rceil$ for sufficiently large $L$. Expanding the exponential through degree $2k$ in \eqref{eq:obs}, all polynomial terms cancel by \eqref{eq:witness}. Since $\int|wf_k|\dd x\le1$, the uniform remainder satisfies
\begin{equation}
 \sup_{|t|\le T}|Y_{\pm f_k}(t)|\le e^T\frac{T^{2k+1}}{(2k+1)!}.
 \label{eq:tail}
\end{equation}
The logarithm on the right is $-(2k+1)\log(2k+1)+O_T(k)=-(2+o(1))L$, hence the bound is at most $\delta$ for small enough $\delta$. The identically zero noisy continuum data are legal for both worlds. For any common estimate $v\in\mathbb C$, $\max(|v-z_k|,|v+z_k|)\ge z_k$. This proves the claimed lower bound using \eqref{eq:zrate}, even on the continuum. It also applies to deterministic adaptive queries, or to worst-case expected absolute loss of a randomized estimator, since the two worlds generate the same zero transcript and the sum of expected distances is at least $2z_k$.

\section{A localized weighted polynomial approximation}
Let $H(x)=\mathbf1_{[0,1]}(x)$ and fix an integer $p$ with $s=2p-1>\alpha+1$.
For an integer $m\ge2$, use the nonnegative periodic kernel
\begin{equation}
 D_m(\theta)=\sum_{j=0}^{m-1}e^{ij\theta},\qquad
 K_m(\theta)=\frac{|D_m(\theta)|^{2p}}{Z_m},\qquad
 Z_m=\int_{-\pi}^\pi|D_m(\theta)|^{2p}\frac{\dd\theta}{2\pi}.
 \label{eq:kernel}
\end{equation}
It is even, normalized on the probability circle, and a trigonometric polynomial of degree $n=p(m-1)$, by expansion of the squared modulus of $D_m^p$. The geometric sum gives
$|D_m(\theta)|\le\min(m,\pi/|\theta|)$ for $0<|\theta|\le\pi$. For $|\theta|\le1/m$, the bounds for $\sin(m\theta/2)$ and $\sin(\theta/2)$ give $|D_m|\ge2m/\pi$ (by continuity at zero). Thus $Z_m\ge (2/\pi)^{2p}m^{2p-1}/\pi$. Integrating the upper bound over $d\le|\theta|\le\pi$ for $d\ge1/m$ yields a bound $C_p m^{-s}d^{-s}$. For smaller $d$ use the probability normalization. Together these show
\begin{equation}
 \int_{d\le|\theta|\le\pi}K_m(\theta)\frac{\dd\theta}{2\pi}
 \le C_p(1+md)^{-s},\qquad 0\le d\le\pi,
 \label{eq:kernel-tail}
\end{equation}
with an enlarged constant depending only on $p$.

Convolve the even periodic function $H(\cos\theta)$ with $K_m$ in this circle measure. The result is an even real trigonometric polynomial of degree at most $n$, between zero and one; write it as $P_n(\cos\theta)$ using Chebyshev polynomials. For a nonjump angle, shifts of magnitude less than the distance to the nearest jump give no convolution error. That distance is $\arcsin|\cos\theta|\ge|\cos\theta|$. At the jump use the trivial error bound. Thus \eqref{eq:kernel-tail} yields the pointwise bound
\begin{equation}
 |P_n(x)-H(x)|\le C_p(1+m|x|)^{-s},\qquad -1\le x\le1 .
 \label{eq:bias}
\end{equation}
By the true envelope,
\begin{equation}
 \int_{-1}^1 |P_n-H|w\,\dd x
 \le 2CC_p m^{-(\alpha+1)}\int_0^m y^\alpha(1+y)^{-s}\dd y
 \le C_{\alpha,C,p}m^{-(\alpha+1)} .
 \label{eq:weighted}
\end{equation}
The integral extending to infinity converges since $s>\alpha+1$. No decaying uniform approximation of the jump was assumed.

\section{Finite measurements and matching rate}
The polynomial alone is not an observable in \eqref{eq:obs}. Put $h=\min(T,\pi/4)/n$ and
\[
 S_h(x)=\frac{\sin(hx)}{\sin h}.
\]
It is odd, increasing, preserves sign throughout $[-1,1]$, and maps that interval onto itself. Sine concavity gives $|S_h(x)|\ge|x|$. Hence $H(S_h(x))=H(x)$ and \eqref{eq:bias} holds also with $P_n(S_h(x))$, without changing the weight or assuming any reflection symmetry.

For a polynomial $P$ let $\norm{P}_c$ denote the sum of absolute monomial coefficients. It is submultiplicative. As the convolution is bounded by one, all its cosine coefficients are bounded by 2. From $T_{j+1}(x)=2xT_j(x)-T_{j-1}(x)$, $T_0=1$, $T_1=x$, the Chebyshev polynomials obey $\norm{T_j}_c\le3^j$ by induction. Hence $\norm{P_n}_c\le2(n+1)3^n$. The identity
\[
 S_h(x)=\frac{e^{ihx}-e^{-ihx}}{2i\sin h}
\]
gives an exact expansion $P_n(S_h(x))=\sum_{j=-n}^n b_j e^{ijhx}$. The Laurent coefficient $\ell^1$ norm of each power $S_h^d$ is at most $(\sin h)^{-d}$, by the binomial formula. Since $\sin h\ge 2h/\pi$ and $\sin h\le1$, we have
\begin{equation}
 \sum_{j=-n}^n |b_j|\le\norm{P_n}_c(\sin h)^{-n}
 \le\exp(n\log n+O_T(n)).
 \label{eq:noise}
\end{equation}
The $2n+1$ tags $jh$ are genuine distinct readings in the given window, chosen before seeing data. Estimate $z$ by $\sum b_j\widetilde Y(jh)$, where $\widetilde Y$ is the noisy reading (the known mean zero can replace the zero tag). The bias is bounded by \eqref{eq:weighted}, applied after the sine substitution, and the noise by $\delta$ times \eqref{eq:noise}. Take
\[
 m=1+\left\lfloor\frac{L}{2p\log L}\right\rfloor,\qquad n=p(m-1)\sim\frac{L}{2\log L}.
\]
Then $\log\delta+n\log n+O_T(n)=-(1/2+o(1))L\le-L/3$ eventually. The noise term is negligible relative to $m^{-(\alpha+1)}$, which proves the matching upper bound with $O(L/\log L)$ actual tags. All constants depend only on the fixed parameters. Since the optimal continuum risk lies between the same lower and the finite-design upper, it has the same order. This completes Theorem~\ref{thm:main}.

\section{Relation to prior work and scope}
The proof uses classical approximation tools, but computes the exact weighted moments and the cost of actual tags. The Jacobi construction uses both marginal laws only via their geometric mean. Isaev and Novikov \cite{in} obtain H\"older-logarithmic stability for synthesis of sufficiently Sobolev-regular functions from a bounded Fourier window (Theorem~3.1). The present result instead estimates one discontinuous bin functional without a smoothness condition on the cross density and identifies a matching minimax power.

A fixed separated support is a different approximation regime: for example, best uniform sign approximation on $[-1,-g]\cup[g,1]$ has exponential degree constant $\tfrac12\log((1+g)/(1-g))$ for fixed $g>0$ \cite{ey}. Taking $g=0$ in such an exponential constant does not resolve the gapless power law proved here.

The result assumes fixed positive $T$ and fixed two-sided comparability parameters with $\alpha\ge0$. It gives neither a sharp multiplicative constant nor a uniform assertion for negative or varying powers, varying boost range, shrinking gaps, atoms, unknown marginal laws, or a statistical shot budget. In particular, the multiplication representation used here establishes legal Hilbert-space spectral pairs under the stipulated prior, not realizability by physical source insertions of the full gravitational algebra in \eqref{eq:physical}. Such a realization result preserving the known marginals, orthogonality and error-controlled moment cancellation is an additional premise for transferring the lower bound. Uniqueness of a gravitational state extension is not addressed.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}